\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PBD}{\operatorname{PBD}}
\newcommand{\K}{\{5,7\}}
\title{Pairwise balanced designs with blocks of five and seven at twenty-seven orders}
\author{Christopher Nelson\\
\small Multitude Observatory - Multipass AI LLC\\
\small ORCID 0009-0008-1359-2574}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give explicit pairwise balanced designs of index one for 27 orders in the set $P_{57}$ of Abel and Bennett. Each design uses blocks of five and seven. We describe how to attach extra points to translated blocks by partitioning a group into sets of translations. This gives thirteen designs, including one on 193 points using the quaternion group extended by a group of order three. A restriction of a plane of order sixteen gives a design on 87 points. A cyclic construction gives one on 439 points. Eight orders follow by transversal designs. Four of the 27 examples appeared in an earlier paper. We supply block lists and a verifier covering all 1,922,436 pairs.
\end{abstract}

\section{The orders}
A $\PBD(v,K)$ is a family of subsets, called blocks, of a $v$-point set,
each of size in $K$, such that every pair of distinct points occurs in
exactly one block. Some sizes may be absent.

\begin{theorem}\label{main}
There is a $\PBD(v,\K)$ for each of the following orders, with the
block counts given in Table~\ref{counts}.
\[
\begin{aligned}
&71,\ 75,\ 87,\ 89,\ 113,\ 133,\ 139,\ 193,\ 347,\ 351,\ 353,\ 355,\ 383,\ 399,\\
&407,\ 413,\ 431,\ 435,\ 439,\ 453,\ 473,\ 483,\ 503,\ 519,\ 531,\ 533,\ 535.
\end{aligned}
\]
\end{theorem}

Abel and Bennett \cite[Theorem 8.2]{ab} give existence for odd $v\ge5$
apart from thirteen exceptions and a set $P_{57}$ of 87 possible
exceptions. See also the row for $\K$ in \cite[p.~251]{hand}.
All 27 orders above belong to $P_{57}$.
The examples on $71,75,113,139$ points already appear in
\cite[Theorem 1]{old}. The earlier example on 87 points uses nines.
Here we obtain 87 without nines and use it to build four larger designs.

Two reports concerning other entries of $P_{57}$ deserve mention.
Dinitz \cite{updates} credits the design at 263 to Yu, Sun, Wu and Abel
(2019). Khoruzhii \cite{kh} reports a Steiner system $S(2,7,211)$,
which uses sevens alone. Neither report enters our proof.
We do not address existence at 43 or the question of sevens alone
at 133. We make no claim of priority, classification or resolvability.
Other constructions may have escaped our search, especially in
unindexed work.

\newpage
\section{Certificates}
\begin{table}[h]
\centering
\caption{Numbers $b_5,b_7$ of blocks of each size.}\label{counts}
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
$v$&$b_5$&$b_7$&$v$&$b_5$&$b_7$&$v$&$b_5$&$b_7$\\
\midrule
71&196&25&351&5880&125&439&1317&3951\\
75&225&25&353&3592&1248&453&7281&1408\\
87&120&121&355&6021&125&473&8206&1408\\
89&190&96&383&4642&1273&483&1575&4793\\
113&364&128&399&3234&2241&503&6718&2813\\
133&609&128&407&7000&601&519&1575&5651\\
139&621&161&413&7567&448&531&4443&4585\\
193&744&528&431&7996&605&533&11221&1408\\
347&5749&121&435&8169&605&535&11796&1185\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{main}]
The file \texttt{anc/blocks.json} supplies the blocks explicitly, keyed
by the decimal representation of $v$. We use labels $0,\ldots,v-1$.
For each key, start a zero array $M$ of length $v^2$. For each block
first check that it lists five or seven distinct integer labels in range.
For each of its pairs $x<y$, check that $M[vx+y]=0$ and set it to one.
Finally check $M[vx+y]=1$ for all $0\le x<y<v$ and compare the two
block counts with Table~\ref{counts}. This procedure succeeds for the
exact set of 27 keys in the theorem. As the pair indices are distinct
by division with remainder, the two tests on $M$ establish uniqueness
and coverage respectively.

With Python 3.10 or later, run the following command in \texttt{anc}.
\begin{verbatim}
python -I -S verify.py
\end{verbatim}
The program uses only the standard library. It prints
$v,b_5,b_7,\binom v2$ for each design and ends with
\begin{verbatim}
PASS 27 designs 152857 blocks 1922436 pairs
\end{verbatim}
\end{proof}

The proof needs only the lists and the finite counts. We next give
construction details, in particular the small data behind the examples
at 89, 133, 193 and 439. For an optional comparison run
\texttt{python -I -S rebuild.py} in the same directory. This starts
with the two small plane restrictions as block lists and generates
the other 25 designs. It compares the lists up to the ordering of
blocks and of points within a block, retaining multiplicities.
The final line is \texttt{All 27 designs match}. Section~\ref{planes}
gives the additional inputs for reproducing the restrictions.
All checks here are computations on integers. The direct test counts
pairs inside every filling along with all the other pairs.

\newpage
\section{Translations and extra points}
Write $\Z_n=\Z/n\Z$. A starter is a list of group elements that we
translate on the left. We may attach an extra point to a translate,
depending on the translating element. Here is the principle in a form
that also works for noncommutative groups.

\begin{lemma}\label{tile}
Let $G$ be a group, $D$ an inverse-closed subset excluding the identity,
and let the ordered differences $x^{-1}y$ over distinct positions in
the starters list each element of $D$ once and nothing else.
Then all left translates cover once exactly the pairs of group elements
whose difference belongs to $D$.

For a starter $R$ of size $r$, suppose $G$ is partitioned into
$r$ classes $C_j$ such that, for every $j$, multiplication
$C_j\times R\to G$ is bijective. Take $r$ new points $p_j$ for
this starter and append $p_j$ to $tR$ whenever $t\in C_j$.
Then each $p_j$ meets every element of $G$ once.
\end{lemma}
\begin{proof}
For a target $(a,b)$ with $a^{-1}b\in D$ the unique starter pair
$(x,y)$ of that difference has the unique translator $ax^{-1}$.
Reversing the target reverses the pair in the same translate.
For a pair $\{p_j,a\}$ use the unique factorization $a=tx$
with $t\in C_j$ and $x\in R$.
\end{proof}

A useful choice for $C_j$ is the fibre over $j$ of a homomorphism
whose restriction to $R$ is bijective onto a group of order $r$.
Indeed, the image of $t$ and the target $tx$ determine the image of
$x$, hence $x$ and then $t$. The examples below also use
classes obtained from tilings, which can work even when there
is no homomorphism onto a group of the requisite size.

\paragraph{Order 89.}
Take $G=\F_2^2\times\Z_{21}$ with label $21a+b$, using binary
addition without carries for $a$. Put $84,\ldots,88$ in a block.
Append 84 to each coset of $\F_2^2\times\{0\}$ and take each coset of
$\{0\}\times 3\Z_{21}$ as a seven. Use the starters
\[
(0,1,44,55,57,66,70),\qquad (0,5,28,73,80),\qquad (0,24,46,71).
\]
The $42+20+12=74$ differences give exactly the complement of the
union of the two subgroups, as direct subtraction verifies.
For the four, append $85+a$ on translation by $(a,b)$. Projection
onto the first coordinate separates its four points.
Lemma~\ref{tile} now covers all pairs left by the cosets and the
block of extra points.

\newpage
\section{A grid with a common filling}
Take $G=\Z_k\times A$, $|A|=q$, and $m$ extra points. Choose $e$
of the latter as a common set $E$. Fill the $m$ points and also
each of the $k$ rows together with $E$ by designs of the required
kind. For $e>1$ require $E$ as a block in each and retain it just
once. For $e=1$ no pair is duplicated. In some cases $k=7$ and
we also take the $q$ columns as blocks.

The differences still needed on $G$ have first coordinate nonzero.
If columns were taken, the second coordinate must also be nonidentity.
Use starters giving exactly these differences. Extend starters of
size four or six as in Lemma~\ref{tile}, using disjoint batches of
extra points exhausting the $m-e$ outside $E$. Starters of sizes
five and seven stay unchanged. No translated block contains two
extra points. The lemma supplies all outstanding pairs. In forming
the classes it suffices to partition $A$ and allow any first
coordinate of a translator, since this coordinate is forced once
the starter position is known.

Two counts help select the starters. Let $a_r$ count starters of
size $r$, and put $\delta=1$ if columns are taken and zero otherwise.
Then
\[
4a_4+6a_6=m-e,\qquad
12a_4+20a_5+30a_6+42a_7=(k-1)(q-\delta).
\]
The second equality counts ordered differences. These tests allow us
to choose sizes before searching for the entries.

\subsection{Order 133}
Use $k=7$, $A=\Z_4^2$, $m=21$, $e=5$ and include the columns.
The fillings are projective planes of order four with $E$ as a line.
Use label $16i+4x+y$ for $(i,(x,y))$. The second column below
uses labels $4x+y$ in $A$.
\[
\begin{array}{ll}
\text{starter}&T\\ \hline
0,\ 17,\ 35,\ 56,\ 68,\ 87,\ 110 &\\
0,\ 24,\ 49,\ 75 &0,\ 2,\ 4,\ 6\\
0,\ 21,\ 34,\ 61 &0,\ 1,\ 10,\ 11\\
0,\ 20,\ 50,\ 94 &0,\ 1,\ 8,\ 9\\
0,\ 23,\ 33,\ 92 &0,\ 2,\ 8,\ 10
\end{array}
\]
The differences give the required $6\cdot15=90$ elements once
each. For each four let $S$ be its projection onto $A$.
In each displayed case the sixteen sums in $S+T$ are distinct.
Thus the four sets $s+T$ for $s\in S$ partition $A$.
Each is itself a complement to $S$ since $S+(s+T)=s+(S+T)$
with unique representations. This gives the desired classes
and accounts for all $4\cdot4=16$ extra points outside $E$.

For the first four the projected labels are $0,8,1,11$.
The corresponding translates of $T$ give the even labels below eight,
the even labels above seven, the odd labels below eight, and the odd
labels above seven, respectively.

\newpage
\subsection{Order 193}
Use $k=7$, $q=24$, $m=25$, $e=1$ and include the columns.
Fill with affine planes of order five.
Let $A=Q_8\rtimes\Z_3$, where $Q_8$ is the quaternion group and
$\rho$ cycles its units $\mathrm i,\mathrm j,\mathrm k$, preserving signs
and fixing $1$. Thus
\[
(u,a)(w,b)=(u\rho^a(w),a+b).
\]
Label $((-1)^s u_r,a)$ by $8a+4s+r$ where
$(u_0,u_1,u_2,u_3)=(1,\mathrm i,\mathrm j,\mathrm k)$.
Extend $\rho$ to $A$ by fixing the $\Z_3$ coordinate.
Use the following starters in $\Z_7\times A$, adding the first and
second images of the last one under $(i,x)\mapsto(2i,\rho(x))$.
\[
\begin{array}{lllllll}
(0,0)&(1,19)&(3,14)&(2,17)&(6,15)&(4,18)&(5,13)\\
(1,23)&(3,16)&(2,15)&(6,8)&(4,7)&(5,0)&\\
(1,23)&(3,4)&(2,0)&(6,14)&(4,10)&(5,19)&\\
(0,0)&(1,11)&(3,1)&(5,7)&&&
\end{array}
\]
The $42+2\cdot30+3\cdot12=138$ differences exhaust the desired
$6\cdot23$ elements. The six classes for the first six are
\[
\begin{array}{lll}
\{0,1,4,5\}&\{2,3,6,7\}&\{8,10,12,14\}\\
\{9,11,13,15\}&\{16,17,20,21\}&\{18,19,22,23\}.
\end{array}
\]
For the second six use the six consecutive intervals of four
labels starting at zero. For each four use the four residue classes
modulo four. For each such class $C$ and corresponding projected
starter $S$, the 24 products $cs$ with $c\in C$, $s\in S$ are
distinct. The order of multiplication matters. This calculation
and the difference test use just the multiplication above. The
batches have total size $6+6+3\cdot4=24$.

\paragraph{Finding the classes.}
One can enumerate the subsets $C$ of translators for which the
sets $cS$ partition $A$ and then partition $A$ into these subsets
$C$. Both steps are small exact cover problems at order 24.
This is the procedure in \texttt{grid193} and \texttt{partition}
in \texttt{rebuild.py}. The classes can be chosen separately for
each starter, since their new points are disjoint. In particular,
there is no need for one quotient of $A$ to separate the entries
of all the fours and another to separate both sixes.

In fact $G$ here has no quotient of order four. Under a homomorphism
to a group of that order, the subgroups $\Z_7$ and $\Z_3$ have trivial
image. Conjugation by the generator of order three therefore shows
that $\mathrm i,\mathrm j,\mathrm k$ have the same image $h$. Since
$\mathrm i\mathrm j=\mathrm k$, we get $h^2=h$, so the quaternion
group also has trivial image. Thus the homomorphism construction
alone could not extend even one of these fours in this group.

\newpage
\subsection{Ten abelian grids}
Use $A=\Z_{q/d}\times\F_2^{\log_2 d}$ and label $(i,c,b)$ by
$qi+dc+b$, reading $b$ in binary. The final column indicates
whether to include column blocks.
\[
\begin{array}{rrrrrrc}
v&k&q&d&m&e&\text{columns}\\ \hline
353&13&24&4&41&1&-\\
383&13&24&4&71&1&-\\
399&13&28&4&35&7&-\\
413&7&56&8&21&5&+\\
453&7&64&64&5&1&+\\
473&7&64&64&25&1&+\\
503&13&36&4&35&5&-\\
531&19&24&4&75&1&-\\
533&7&64&64&85&1&+\\
535&7&64&64&87&7&-
\end{array}
\]
For example, at 533 take 21 fours and three sevens. The fours
use $84=85-1$ new points, and $21\cdot12+3\cdot42=378=6\cdot63$.
The 64 columns and $3\cdot448$ translates give all 1,408 sevens.

In the dictionary \texttt{starters} in \texttt{rebuild.py}, each
list starts with a multiplicity 1 or 3. Take the remaining labels
as a starter. For multiplicity 3, include also its first two images
under the following map. Multiply $i$ by $2,3,7$ for $k=7,13,19$
respectively. Double $c$ at 399 and leave it fixed elsewhere.
On each complete two-bit digit of $b$, starting from the low end,
cycle $1,2,3$ and fix zero. Leave a single high bit unchanged.

For a four, take two binary linear forms on $b$, also allowing the
parity bit of $c$ at $q=24$. Choose forms that jointly separate the
entries. For a six use $c$ at $q=24$, and at $q=36$ use
$(c\bmod 3,\ell(b))$ with $\ell$ a separating binary form in the
sense that the six images are distinct. These are homomorphisms.
The function \texttt{translated} finds the forms by trying coefficient
masks in increasing order (lexicographically for pairs), checks the
full ordered difference list and counts the extra points used.

For the fillings of orders $m$ and $q+e$, the function \texttt{fill}
checks the pairs before use. Besides orders $71,75,87$, it uses a
single block at 5, projective lines in dimensions two and three over
$\F_4$ at 21 and 85, and the affine plane at 25. At 35 take five
groups of seven and the transversals with entry $x+iy$ in group
$i=0,\ldots,4$ for $x,y\in\F_7$. At 41 and 61 use respectively
two and three cyclic starters listed there. At 65 intersect the
lines of the projective plane over $\F_{16}$ with
$X^5+Y^5+Z^5=0$, keeping the intersections of size five.
For $e>1$ the first block of size $e$ in each filling is mapped
onto the common set.

\newpage
\section{Plane restrictions and a cyclic design}\label{planes}
In the incidence tables of Moorhouse \cite{moor}, number rows and
labels from zero. For 71 restrict the rows of \texttt{semi2} to
the selected labels. For 87 select rows of \texttt{semi4} and for
each label take the set of selected rows containing it. Thus the
second construction uses the dual plane. The two selections are
given in \texttt{chosen} in \texttt{rebuild.py}.
The counts of intersections of sizes $1,5,7$ are respectively
$(52,196,25)$ and $(32,120,121)$. Deleting singleton intersections
loses no pair. The unique line on two points, or the unique point
on two lines, gives the required pair property.
To check the incidence tables, selections and resulting lists, save
the two files \texttt{planes/semi2} and \texttt{planes/semi4} and run
\begin{verbatim}
python -I -S rebuild.py semi2 semi4
\end{verbatim}
This adds the message \texttt{Plane restrictions match}. The selections
depend on the numbering in those tables.

\paragraph{Order 439.}
Use the following four starters in $\Z_{439}$.
\[
\begin{array}{rrrrrrr}
49&426&168&331&253&&\\
270&436&297&312&396&111&371\\
38&369&194&172&173&160&405\\
284&300&382&85&371&195&307
\end{array}
\]
Multiply each by $1$, $267$ and $267^2$ in turn. The resulting twelve
starters give each nonzero ordered difference once. A short way to
check the arithmetic is to mark $(267^j(y-x))\bmod439$ for
$0\le j<3$ and every ordered pair of distinct entries in each
displayed row. The $3(20+3\cdot42)=438$ marks are distinct.
All translates therefore give the design by Lemma~\ref{tile}.

\section{Eight transversal products}
Take $k$ copies of a design on $n+e$ points, sharing $e$ points
and otherwise disjoint. For $e>1$ share a block of size $e$ and
keep it only once. Label the private points of each copy by
$n$ symbols. Use an array of $n^2$ rows and $k$ columns in which
each ordered pair occurs once in each pair of distinct columns.
A row specifies a block by choosing one private point in each copy.
These blocks cover precisely the missing pairs, each once, giving
order $kn+e$.

\newpage
\noindent
The parameters and source designs are as follows.
\[
\begin{array}{r|rrrrrrrr}
v&347&351&355&407&431&435&483&519\\ \hline
k&5&5&5&5&5&5&7&7\\
n&68&70&70&80&86&87&68&74\\
e&7&1&5&7&1&0&7&1\\
n+e&75&71&75&87&87&87&75&75
\end{array}
\]
For $n=80$ use the product of arrays over $\F_{16}$ and $\F_5$.
In each factor use all rows $(a+bt_i)_i$ with distinct column
labels $t_i$. Two entries determine $a,b$ in each factor.

For all other arrays start with a pairwise balanced design on
$n$ symbols whose line sizes are prime powers at least $k$.
Use the $n$ constant rows. On each line of size $s$, label its
points by $\F_s$ and take $(a+bt_i)_i$ as above with $b\ne0$.
Two distinct prescribed symbols force their line, then $a,b$.
Equal symbols occur together only in their constant row.

For 68 and 70 delete five and three affine points, respectively,
of the graph $y=x^2$ in the projective plane of order eight.
For 74 delete seven such points in the affine plane of order nine.
Every line originally has nine points and loses at most two by
the quadratic equation, with at most one lost on a vertical line
and none at infinity. For 68 and 74 see Abel's constructions
in \cite{sage}. For 86 use groups $(g,y)$, $0\le g<8$,
$y\in\F_{11}$, deleting two points of the last group. Take the
groups themselves and the surviving points on each $y=ag+b$.
Points in distinct groups determine $a,b$, and the sizes are
$7,8,9,11$. For 87 the design of Section~\ref{planes} itself
serves. The program checks every two-column projection.

\paragraph{How the work was made.}
GPT found or constructed 21 designs, Claude five and Gemini one. Claude or Gemini checked each GPT design. GPT checked the designs by Claude and Gemini, assembled the data and wrote this paper. These are checks by AI models. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.

\end{document}